\documentclass[11pt,a4paper]{article}
\usepackage[hmargin=1.0in,vmargin=0.88in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\DeclareMathOperator{\Rea}{Re}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ii}{\mathrm i}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\title{Primitive resonant Rossby wavevectors\\ at every nonzero zonal wavenumber}
\author{Peiwei Wu \qquad Qian Peng$^{*}$\\[0.5ex]\small $^{*}$Corresponding author}
\date{}
\hypersetup{
  pdftitle={Primitive resonant Rossby wavevectors at every nonzero zonal wavenumber},
  pdfauthor={Peiwei Wu and Qian Peng},
  pdfkeywords={Rossby wave resonance, Pell equation, Kopp's Conjecture 6}
}
\begin{document}
\makeatletter
\begin{center}
  {\LARGE\@title\par}\vspace{1ex}
  {\normalsize\begin{tabular}{c}\@author\end{tabular}\par}
\end{center}
\makeatother
\begin{abstract}
We prove Kopp's Conjecture~6 for the Rossby dispersion relation on the square torus at infinite deformation radius. For every fixed nonzero integer zonal wavenumber $a$, there are infinitely many positive integers $b$ such that $(a,b)$ belongs to a primitive resonant triad with three nonzonal modes. We can require $\gcd(a,b)=1$. Under this requirement the admissible residue classes $c\bmod m$ for $m>0$ are exactly those with $\gcd(c,\gcd(a,m))=1$, and each contains arbitrarily large such $b$. The construction expresses the resonance condition through a quadratic discriminant and uses Pell solutions to make that discriminant a square. The main results are formalized in Lean~4.
\end{abstract}

\section{The fixed-wavenumber problem}

For the Charney--Hasegawa--Mima equation on a square periodic domain at infinite deformation radius, a mode with wavevector $(a,b)\in\Z^2\setminus\{0\}$ has frequency proportional to $a/(a^2+b^2)$. Identifying the vector with $w=a+\ii b$ and removing the common factor gives $\omega(w)=\Rea(1/w)$. A triad with output $w$ and inputs $z,w-z$ is resonant if
\begin{equation}\label{eq:res}
  \omega(z)+\omega(w-z)=\omega(w).
\end{equation}
We require all three modes to be nonzonal. For $z=x+\ii y$ this means $ax(a-x)\ne0$. The triad is primitive if $\gcd(a,b,x,y)=1$. Write $\Lambda'$ for the set of integer outputs $(a,b)$ of such triads, as in \cite[(1.20)]{Kopp}. In particular, a nonzonal resonant triad whose output has coprime coordinates is primitive.

Bustamante and Hayat classified resonant triads using quadratic forms~\cite{BH}. The pure-cube family gives outputs $(s^4,st^3)$ on the lines $a=s^4$~\cite[(1.16)--(1.18)]{Kopp}. Kopp also proved that each rational line through the origin with nonzero finite slope contains infinitely many points of $\Lambda'$~\cite[Theorem~4]{Kopp}. His Conjecture~6 asks whether $\{b\in\Z:(a,b)\in\Lambda'\}$ is infinite for every fixed nonzero $a$~\cite[p.~358]{Kopp}. We prove this and determine which residue classes can be reached with coprime output coordinates.

\begin{theorem}\label{thm:main}
Fix a nonzero integer $a$. For every positive integer $m$, every integer $c$ coprime to $a$, and every $H>0$, there are integers $b,x,y$ with $b>H$ such that
\[
  b\equiv c\pmod{m},\qquad \gcd(a,b)=1,
\]
and $w=a+\ii b$, $z=x+\ii y$, $w-z$ form a fully nonzonal resonant triad. In particular, there are infinitely many primitive resonant wavevectors on $\{a\}\times\Z$.
\end{theorem}

\begin{corollary}\label{cor:classes}
Fix $a\ne0$ and $m>0$. There are arbitrarily large $b\equiv c\pmod m$ with $\gcd(a,b)=1$ and $(a,b)\in\Lambda'$ if and only if $\gcd(c,\gcd(a,m))=1$.
\end{corollary}
\begin{proof}
A prime dividing $a$, $m$, and $c$ divides every $b\equiv c\pmod m$. Conversely, assume $\gcd(c,\gcd(a,m))=1$. Let $L$ be the product of the primes dividing $a$ that do not divide $c$, with empty product one. Put $c'=c+mL$. If $p\mid a$ and $p\nmid c$, then $p\mid L$ and $c'\equiv c\not\equiv0\pmod p$. If $p\mid a$ and $p\mid c$, then $p\nmid L$ and the assumed gcd condition gives $p\nmid m$. Thus $p\nmid c'$ in either case. Apply Theorem~\ref{thm:main} to $c'$.
\end{proof}

\section{From the resonance equation to a Pell equation}

Let $a,C$ be positive integers and put $D=a^2+C^2$. We will choose $b$ of the form $C+DT$ with $T>0$. Set $q=z(w-z)/w^2$. The frequency defect before taking real parts is $(q^{-1}-1)/w$. To make it purely imaginary, choose $q=-T(C+\ii a)$, which gives
\begin{equation}\label{eq:real}
  \frac{1}{z}+\frac{1}{w-z}-\frac{1}{w}
  =\frac{-C+\ii a-DT}{DTw}
  =\frac{\ii}{DT}.
\end{equation}
The last equality follows from $\ii w=-b+\ii a$. The normalized input $z/w$ must solve $u(1-u)=q$, with discriminant $1-4q$. Writing its square root as $W+\ii aR$ gives
\[
 T=RW/2,\qquad W^2-a^2R^2-1=2CRW.
\]
The second equation is the Pell equation $P^2-DR^2=1$ after setting $P=W-CR$. The next lemma records the parity and nonzonal conditions needed to turn these identities into a triad.

\begin{lemma}\label{lem:map}
Suppose $P,R$ are positive integers satisfying $P^2-DR^2=1$ with $R$ even. Put
\[
 W=P+CR,\qquad T=RW/2,\qquad b=C+DT,\qquad w=a+\ii b.
\]
Then $z=w(1-W-\ii aR)/2$ is a Gaussian integer. These choices give a fully nonzonal resonant triad, and $\Rea z>a$.
\end{lemma}
\begin{proof}
The Pell equation makes $P$ odd. Thus $W$ is odd and $z\in\Z[\ii]$. Expanding the norm equation in terms of $W$ gives $W^2-a^2R^2-1=2CRW$. Consequently
\[
 z(w-z)=\frac{w^2}{4}\bigl(1-(W+\ii aR)^2\bigr)
       =-T(C+\ii a)w^2 .
\]
All factors on the right are nonzero, so~\eqref{eq:real} applies. For the real part of the input we have
\[
 \frac{2\Rea z}{a}=1-W+bR
     =1-P+\tfrac12(P^2-1)W.
\]
Since $R\ge2$ and $D\ge2$, the Pell equation gives $P\ge3$. Also $W\ge P$, so $(P^2-1)W/2\ge4P>P+1$. This proves $\Rea z>a$ and hence $\Rea(w-z)<0$.
\end{proof}

\section{Infinitude in each admissible progression}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
First take $a>0$. Write $S=am$ and choose an integer $C>a^2$ with $C\equiv c\pmod S$. For $D=a^2+C^2$ we have $C^2<D<(C+1)^2$, so $D$ and $DS^2$ are nonsquares. Pell's theorem gives positive integers $U,V$ with $U^2-DS^2V^2=1$~\cite{Lenstra}. In $\Z[\sqrt D]$ take
\[
 (U+SV\sqrt D)^{2j}=P_j+R_j\sqrt D,\qquad j\ge1 .
\]
Taking norms gives $P_j^2-DR_j^2=1$. The coefficient of $\sqrt D$ in the square of $U+SV\sqrt D$ is $2USV$, so it stays divisible by $2S$ in every positive power of that square. The coefficients are positive and $R_{j+1}\ge P_1R_j$ with $P_1>1$. By Lemma~\ref{lem:map}, $T_j=R_j(P_j+CR_j)/2$ is a multiple of $S$ and $b_j=C+DT_j\to\infty$. Thus $b_j\equiv c\pmod{am}$, which gives $b_j\equiv c\pmod m$ and $\gcd(a,b_j)=\gcd(a,c)=1$.

For $a<0$, apply the positive case to $|a|$ and reflect all three wavevectors by $v\mapsto-\bar v$. This fixes each meridional component, reverses the zonal components and negates every frequency, preserving~\eqref{eq:res}.
\end{proof}

\section{An explicit orbit and its verification}

To obtain an infinite family on a given line $a>0$, take $C=1$ and $D=a^2+1$. A positive unit of norm one is
\[
 (a+\sqrt{a^2+1})^2=(2a^2+1)+2a\sqrt{a^2+1}.
\]
Every positive power has $2a\mid R_j$, giving $b_j\equiv1\pmod a$. At $a=2$ the first power has $(P,R)=(9,4)$ and the construction gives
\[
 (512,-794)+(-510,925)=(2,131).
\]

The companion Python script generates terms of this orbit and checks the frequency equality with exact rational arithmetic. To reproduce the example, run
\begin{verbatim}
python3 anc/check_rossby_orbit.py --zonal 2 --terms 1
\end{verbatim}

\paragraph{Formalization.}
The Lean~4 development uses the rational dispersion relation on integer wavevectors. The declarations \texttt{kopp\_conjecture\_six}, \texttt{primitive\_progression\_unbounded}, and \texttt{admissible\_progressions} establish the original conjecture, Theorem~\ref{thm:main}, and Corollary~\ref{cor:classes}, respectively. For the progression result the formal proof imposes the requested height by scaling the Pell discriminant. It also verifies the $C=1$ orbit and the example $(2,131)$. The source and build instructions are available in the \href{https://github.com/PEIWEIWU-AYS/rossby-vertical-fibers/tree/v1.0.0}{versioned GitHub repository} and the \href{https://doi.org/10.5281/zenodo.24590353}{Zenodo archive}.

\paragraph{Author contributions and use of AI.}
Peiwei Wu and Qian Peng jointly directed the research, guided the exploration of the proof, and contributed to the writing. OpenAI Codex was used in developing the proof, writing and checking the Lean formalization, and drafting and revising the manuscript. The authors take responsibility for the work.


\begin{thebibliography}{9}
\raggedright
\bibitem{BH} M.~D. Bustamante and U. Hayat, Complete classification of discrete resonant Rossby/drift wave triads on periodic domains, \emph{Commun. Nonlinear Sci. Numer. Simul.} \textbf{18} (2013), 2402--2419. \href{https://doi.org/10.1016/j.cnsns.2012.12.024}{doi:10.1016/j.cnsns.2012.12.024}.
\bibitem{Kopp} G.~S. Kopp, The arithmetic geometry of resonant Rossby wave triads, \emph{SIAM J. Appl. Algebra Geom.} \textbf{1} (2017), 352--373. \href{https://doi.org/10.1137/16M1077593}{doi:10.1137/16M1077593}.
\bibitem{Lenstra} H.~W. Lenstra, Jr., Solving the Pell equation, \emph{Notices Amer. Math. Soc.} \textbf{49} (2002), 182--192. \href{https://pub.math.leidenuniv.nl/~lenstrahw/PUBLICATIONS/2002a/art.pdf}{Author's offprint}.
\end{thebibliography}
\end{document}